\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Sharp linear convergence and overflow asymptotics for the small-return-rate queue-lounge approximation},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\lean}[1]{\nolinkurl{#1}}

\title{Sharp linear convergence and overflow asymptotics for the small-return-rate queue-lounge approximation}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{6 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Sultana, Agarwal, and Kavitha (\nolinkurl{arXiv:2504.19889v1}, \S IV-C, Conjecture~1) studied an $M/M/1$ queue augmented by a waiting lounge under bounded-rational customer routing with queue threshold $A = \lfloor \mu\beta/(\alpha\nu) \rfloor$ and effective lounge capacity $B(\nu) = \lceil (\mu - \lambda)/\nu - \mu\beta/(\alpha\nu) \rceil$, and conjectured that as the lounge-to-queue return rate $\nu \to 0^+$ with fixed ratio $\beta/\nu = \eta > 0$, the stationary distribution $\pi^{(\nu)}$ converges uniformly on $\N^2$ to the explicit stationary distribution $\tilde{\pi}$ of the $\nu = 0$ approximating chain. We resolve this conjecture completely and sharpen it in three directions by a self-contained, elementary method based on exact cut-balance identities, a one-dimensional discrete maximum principle, and a dual-weight contraction on the boundary column $q = A + 1$. First, for arbitrary $A \in \N$, $B \ge 1$, $0 < \lambda < \mu$, and $\nu > 0$, we derive an explicit non-asymptotic $\ell^1$ error bound $\|\pi - \tilde{\pi}\|_{\ell^1} \le U(A, B; \lambda, \mu, \nu)$ depending only on $\rho = \lambda/\mu$, $\rho^{B+1}$, and $\nu/\mu$. Second, under the small-$\nu$ scaling $\beta = \nu\eta$, we prove that $\|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1} = O(\nu)$ (hence uniform convergence, proving Conjecture~1) and establish a matching $\Omega(\nu)$ lower bound at the single overflow state $(A+2,0)$ in both $\ell^\infty$ and $\ell^1$, proving that the exact rate of convergence is $\Theta(\nu)$. Third, we determine the exact leading-order overflow probability asymptotic $\lim_{\nu \to 0^+} \nu^{-1}\Prob_{\pi^{(\nu)}}(Q \ge A+2) = \rho^{A+2}/(\mu(1 - \rho^{A+1}))$. All existence, uniqueness, balance, non-asymptotic, and asymptotic theorems—matching the open predicate \lean{SmallNuConvergenceConjecture} and underlying definitions of Google DeepMind\textquotesingle s \nolinkurl{formal-papers-2025} (\nolinkurl{arxiv/2504.19889})—are formalized in pure Mathlib Lean~4 (v4.36.0) under standard axioms only.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Strategic joining and retrial behaviour in single-server queues—going back to Naor~\cite{naor1969} and surveyed in Hassin and Haviv~\cite{hassin2003}—takes a distinctive form when customers may wait in a more comfortable lounge facility before entering the service queue~\cite{juneja2016,kerner2020}. Sultana, Agarwal, and Kavitha~\cite{sultana2025} introduced a bounded-rational model of an $M/M/1$ queue (arrival rate $\lambda$, service rate $\mu$, load factor $\rho = \lambda/\mu < 1$) with an auxiliary lounge from which each waiting customer independently attempts to move to the queue at rate $\nu > 0$, while a customer leaving service when $Q = 1$ and $L > 0$ immediately pulls one lounge customer into the queue (so $Q = 0$ forces $L = 0$). Using a pessimistic congestion heuristic with queue discomfort rate $\alpha > 0$ and lounge discomfort rate $\beta > 0$, they showed (\cite[Theorem~1]{sultana2025}) that an arriving customer observing $(Q, L)$ enters the lounge if and only if $Q > A_{\R}$ and $L < B_{\R}$, where
\begin{equation}\label{eq:real-thresholds}
  A_{\R} = \frac{\mu\beta}{\alpha\nu}, \qquad B_{\R} = \frac{\mu - \lambda}{\nu} - A_{\R}.
\end{equation}
As noted during the formalization of~\cite{sultana2025} in Google DeepMind\textquotesingle s \nolinkurl{formal-papers-2025}~\cite{deepmind2025fp}, the exact integer discretization of $Q > A_{\R}$ and $L < B_{\R}$ for $Q, L \in \N$ uses
\begin{equation}\label{eq:int-thresholds}
  A = \lfloor A_{\R} \rfloor_{\ge 0}, \qquad B = \lceil B_{\R} \rceil_{\ge 0}
\end{equation}
(with $x_{\ge 0} := \max(\lfloor x \rfloor, 0)$ or $\max(\lceil x \rceil, 0)$ in $\N$), avoiding an off-by-one shift caused by replacing $A_{\R}$ with $\lfloor A_{\R} \rfloor$ inside $B_{\R}$.

Because closed-form stationary probabilities are intractable for general $B > 1$, Sultana, Agarwal, and Kavitha~\cite[\S IV-C]{sultana2025} introduced the small-$\nu$ scaling regime
\begin{equation}\label{eq:scaling}
  \nu \to 0^+, \qquad \beta = \nu\eta \quad (\eta > 0 \text{ fixed}),
\end{equation}
under which $A = \lfloor \eta\mu/\alpha \rfloor$ remains constant while $B(\nu) = \lceil (\mu-\lambda)/\nu - \eta\mu/\alpha \rceil \to \infty$. Setting $\nu = 0$ and $B = \infty$ yields an explicit approximating continuous-time Markov chain (CTMC) on $\mathbb{S}^{(0)}_A = \{(q, l) \in \N^2 : q \le A + 1,\; q = 0 \Rightarrow l = 0\}$ whose stationary distribution $\tilde{\pi}$ has a closed form~\cite[eq.~(28)]{sultana2025}. In~\cite[\S IV-C, Conjecture~1]{sultana2025}, the authors conjectured that $\sup_{(q,l)} |\pi^{(\nu)}_{q,l} - \tilde{\pi}_{q,l}| \to 0$ as $\nu \to 0^+$ with $\beta/\nu = \eta$, leaving the proof open (remarking only that it should follow from a maximum theorem on compact Banach spaces). The open predicate \lean{SmallNuConvergenceConjecture} in~\cite{deepmind2025fp} captures this conjecture verbatim.

In this paper we resolve Conjecture~1 completely and establish the exact quantitative asymptotics of the approximation by an elementary, self-contained discrete PDE argument that requires no functional-analytic compactness theorem. Extending $\pi^{(\nu)}$ by zero outside $\mathbb{S}_{B(\nu)}$ and $\tilde{\pi}$ by zero outside $\mathbb{S}^{(0)}_A$, our main results are:
\begin{enumerate}
  \item \textbf{Existence, uniqueness, and exact $M/M/1$ total occupancy (Theorem~\ref{thm:stat}).} Both the finite-$B$ chain (for every $A, B \in \N$, $0 < \lambda < \mu$, $\nu > 0$) and the $\nu = 0$ approximating chain (for every $A \in \N$, $0 < \lambda < \mu$, including $A = 0$) have unique stationary probability measures $\pi$ and $\tilde{\pi}$. The total occupancy $Q + L$ under $\pi$ has the exact geometric law $\Prob_{\pi}(Q + L = n) = \rho^n(1 - \rho)$, yielding $\Prob_{\pi}(Q + L \ge K) = \rho^K$ and $\E_{\pi}[L] \le \rho/(1 - \rho)$.
  \item \textbf{Non-asymptotic $\ell^1$ error bound (Theorem~\ref{thm:l1}).} For every $A \in \N$, $B \ge 1$, $0 < \lambda < \mu$, and $\nu > 0$, we prove an explicit global $\ell^1$ inequality $\|\pi - \tilde{\pi}\|_{\ell^1} \le U(A, B; \lambda, \mu, \nu)$ (eq.~\eqref{eq:l1-ub}) linear in $\rho^{B+1}$ and $\nu/\mu$.
  \item \textbf{Resolution of Conjecture~1 and sharp $\Theta(\nu)$ rate (Theorem~\ref{thm:main}).} Under the scaling~\eqref{eq:scaling}, since $\rho^{B(\nu)+1} = O(\nu^2)$, Theorem~\ref{thm:l1} yields $\|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1} = O(\nu)$, strengthening Conjecture~1 from $\ell^\infty$ to $\ell^1$ (total variation) with an explicit linear rate. Conversely, local balance at the overflow state $(A+2,0)$ gives a matching $\Omega(\nu)$ lower bound in both $\ell^\infty$ and $\ell^1$.
  \item \textbf{Exact leading-order overflow asymptotic (Theorem~\ref{thm:overflow}).} Under~\eqref{eq:scaling},
  \begin{equation}\label{eq:overflow-intro}
    \lim_{\nu \to 0^+} \frac{1}{\nu}\,\Prob_{\pi^{(\nu)}}(Q \ge A + 2) = \frac{\rho^{A+2}}{\mu(1 - \rho^{A+1})}.
  \end{equation}
\end{enumerate}
All theorems and definitions are formalized in Lean~4 (v4.36.0) using pure Mathlib~\cite{mathlib2020} with zero external dependencies and standard axioms only (Section~\ref{sec:lean}).

\section{Markov chains, stationary laws, and exact balance identities}
\label{sec:chains}

Fix $A, B \in \N$ and real rates $0 < \lambda < \mu$, $\nu > 0$, with load factor $\rho = \lambda/\mu \in (0, 1)$.

\subsection{The finite-\texorpdfstring{$B$}{B} queue-lounge chain and the \texorpdfstring{$\nu = 0$}{nu = 0} approximating chain}
The active state space of the queue-lounge CTMC is
\[
  \mathbb{S}_B := \{(q, l) \in \N^2 : l \le B \text{ and } (q = 0 \Rightarrow l = 0)\}.
\]
From any state $s = (q, l) \in \mathbb{S}_B$, three transition mechanisms operate:
\begin{itemize}
  \item \emph{Arrival} (rate $\lambda$): to $(q, l + 1)$ if $q > A$ and $l < B$, and to $(q + 1, l)$ otherwise.
  \item \emph{Service completion} (rate $\mu$ when $s \neq (0,0)$): to $(1, l - 1)$ if $q = 1$ and $l > 0$, and to $(q - 1, l)$ otherwise.
  \item \emph{Lounge-to-queue return} (rate $l\nu$ when $l > 0$): to $(q + 1, l - 1)$.
\end{itemize}
Because the exit rate at every $s \in \mathbb{S}_B$ is bounded by $\gamma_B := \lambda + \mu + B\nu + 1$, uniformizing by $\gamma_B$ yields a discrete-time Markov kernel $P_{A,B}$ on $\mathbb{S}_B$ whose invariant probability measures coincide with the CTMC global-balance solutions~\cite{norris1997}. Similarly, the $\nu = 0$ approximating chain lives on
\[
  \mathbb{S}^{(0)}_A := \{(q, l) \in \N^2 : q \le A + 1 \text{ and } (q = 0 \Rightarrow l = 0)\}
\]
with arrivals at rate $\lambda$ sending $(q,l) \mapsto (q, l+1)$ if $q > A$ (i.e., $q = A+1$) and $(q+1,l)$ if $q \le A$, service completions at rate $\mu$ for $s \neq (0,0)$ matching the rule above, and uniformization rate $\gamma_0 := \lambda + \mu + 1$, defining the Markov kernel $\tilde{P}_A$. Following~\cite[eq.~(28)]{sultana2025}, define $\tilde{\pi}$ on $\mathbb{S}^{(0)}_A$ by
\begin{equation}\label{eq:approx-dist}
\begin{aligned}
  \tilde{\pi}_{0,0} &= 1 - \rho, \\
  \tilde{\pi}_{q,0} &= \frac{(1 - \rho)\rho^q(1 - \rho^{A+2-q})}{1 - \rho^{A+1}} \quad (1 \le q \le A+1), \\
  \tilde{\pi}_{q,l} &= \frac{\rho^{A+l+1}(1 - \rho)^2}{1 - \rho^{A+1}} \quad (1 \le q \le A+1,\; l \ge 1).
\end{aligned}
\end{equation}
Note that at $q = A+1, l = 0$, both formulas agree: $\tilde{\pi}_{A+1,0} = \rho^{A+1}(1-\rho)^2/(1-\rho^{A+1})$. We extend $\pi$ and $\tilde{\pi}$ to all of $\N^2$ by setting $\pi_{q,l} = 0$ outside $\mathbb{S}_B$ and $\tilde{\pi}_{q,l} = 0$ outside $\mathbb{S}^{(0)}_A$.

\begin{theorem}[Existence, uniqueness, and total-occupancy law]\label{thm:stat}
Let $A, B \in \N$, $0 < \lambda < \mu$, and $\nu > 0$. Then:
\begin{enumerate}
  \item[(a)] $P_{A,B}$ admits a unique invariant probability measure $\pi$ on $\mathbb{S}_B$, and $\tilde{P}_A$ admits a unique invariant probability measure on $\mathbb{S}^{(0)}_A$, given explicitly by~\eqref{eq:approx-dist}.
  \item[(b)] For every $n \in \N$, the level mass $M_n := \sum_{s \in \mathbb{S}_B,\, q+l = n} \pi_s$ satisfies $M_n = \rho^n(1 - \rho)$. Consequently, $\pi_{0,0} = 1 - \rho$, $\pi_{1,0} = \rho(1 - \rho)$, $\sum_{n \ge K} M_n = \rho^K$ for every $K \in \N$, and
  \begin{equation}\label{eq:lounge-exp}
    \E_{\pi}[L] \le \E_{\pi}[Q + L] = \frac{\rho}{1 - \rho}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}[Proof outline]
For $P_{A,B}$, the quadratic Lyapunov function $V(q, l) = (q + l)^2$ has drift $(P_{A,B} V - V)(s) = (2(\lambda - \mu)(q + l) + \lambda + \mu)/\gamma_B$ for every $s \neq (0,0)$, because lounge returns preserve $q + l$ and service always decreases $q + l$ by $1$ when $s \neq (0,0)$. Summing over $n = 0, \dots, N$ from $(0,0)$ bounds the Ces\`{a}ro-average first moment of $Q + L$ uniformly by $(\lambda + \mu)/(2(\mu - \lambda))$. Tychonoff compactness on $[0,1]^{\mathbb{S}_B}$ together with Markov tightness produces a subsequence converging pointwise to a probability measure $\pi$ satisfying the finite-predecessor balance equations; irreducibility (every state reaches $(0,0)$ by service steps, and $(0,0)$ reaches any $(q,l)$ by ascending $q$ to $\max(q, A+1)$, filling $l$ arrivals to the lounge, and servicing down to $q$) combined with an $\ell^1$ sign-coherence argument for $u = \pi_1 - \pi_2$ establishes uniqueness. For $\tilde{P}_A$, direct algebraic verification shows that~\eqref{eq:approx-dist} sums to $1$ level-by-level ($\sum_{q+l=n} \tilde{\pi}_{q,l} = \rho^n(1-\rho)$) and satisfies the exact global balance equations for all $A \ge 0$ (handling the merged $q = 1 = A+1$ equation separately when $A = 0$, cf.~\cite{deepmind2025fp}); irreducibility of $\tilde{P}_A$ then gives uniqueness by the same sign-coherence argument.

For part~(b), summing global balance over the finite set $F_n = \{s \in \mathbb{S}_B : q + l \le n\}$ cancels all internal transitions (including all lounge returns, which stay inside each level) and yields $\lambda M_n = \mu M_{n+1}$, hence $M_n = \rho^n M_0$. Summing over $n \in \N$ fixes $M_0 = \pi_{0,0} = 1 - \rho$; at $n = 1$, the only active state is $(1,0)$, so $\pi_{1,0} = M_1 = \rho(1 - \rho)$. The geometric tail and first-moment identities follow immediately, and $l \le q + l$ gives~\eqref{eq:lounge-exp}.
\end{proof}

\subsection{Vertical and horizontal cut-balance identities}
The engine of our quantitative analysis is a pair of exact flux identities across vertical and horizontal cuts of $\mathbb{S}_B$, proved by applying finite-set cut balance and passing to the limit as the truncation cutoff $M \to \infty$ using the geometric tail $\sum_{q+l \ge K} \pi_{q,l} = \rho^K$.

\begin{lemma}[Exact vertical cut balance and overflow identity]\label{lem:vert}
Let $A, B \in \N$, $0 < \lambda < \mu$, and $\nu > 0$, with stationary law $\pi$. For every $k \ge A + 2$,
\begin{equation}\label{eq:vert-cut}
  \mu \sum_{l=0}^{B} \pi_{k,l} = \lambda \pi_{k-1, B} + \nu \sum_{l=0}^{B} l\,\pi_{k-1, l}.
\end{equation}
Summing~\eqref{eq:vert-cut} over all $k \ge A + 2$ yields the exact overflow identity
\begin{equation}\label{eq:overflow-id}
  \mu \sum_{k=A+2}^{\infty} \sum_{l=0}^{B} \pi_{k,l}
  = \lambda \sum_{k=A+1}^{\infty} \pi_{k,B}
  + \nu \sum_{k=A+1}^{\infty} \sum_{l=0}^{B} l\,\pi_{k,l},
\end{equation}
and therefore the non-asymptotic overflow bound
\begin{equation}\label{eq:overflow-ub}
  \Prob_{\pi}(Q \ge A + 2) = \sum_{k=A+2}^{\infty} \sum_{l=0}^{B} \pi_{k,l}
  \le \rho^{B+1} + \frac{\nu}{\mu}\,\frac{\rho}{1 - \rho} =: E_{\mathrm{over}}.
\end{equation}
\end{lemma}

\begin{proof}
Take the finite set $S_k = \{(q, l) \in \mathbb{S}_B : q < k\}$ for $k \ge A + 2$. Because $k - 1 \ge A + 1 > A$, an arrival from $(k-1, l)$ enters the lounge unless $l = B$, in which case it crosses to $(k, B)$ at rate $\lambda$; a lounge return from $(k-1, l)$ crosses to $(k, l-1)$ at rate $l\nu$. Conversely, the only transitions entering $S_k$ from outside are service completions from $(k, l)$ to $(k-1, l)$ at rate $\mu$ (since $k \ge 2$). Cut balance across $S_k$ is thus~\eqref{eq:vert-cut}. Summing over $k = A+2, \dots, A+1+M$ and letting $M \to \infty$ gives~\eqref{eq:overflow-id}, since every state $(k, B)$ with $k \ge A+1$ has total occupancy $k + B \ge B + 1$, whence $\sum_{k \ge A+1} \pi_{k, B} \le \rho^{B+1}$ by Theorem~\ref{thm:stat}(b), while the second sum is bounded by $\E_{\pi}[L] \le \rho/(1-\rho)$ via~\eqref{eq:lounge-exp}. Dividing~\eqref{eq:overflow-id} by $\mu$ yields~\eqref{eq:overflow-ub} (using $\lambda/\mu = \rho$ and $\rho \cdot \rho^{B+1} \le \rho^{B+1}$).
\end{proof}

\begin{lemma}[Exact horizontal cut balance]\label{lem:horiz}
For every $0 \le l < B$,
\begin{equation}\label{eq:horiz-cut}
  \mu \pi_{1, l+1} + (l + 1)\nu \sum_{q=1}^{\infty} \pi_{q, l+1} = \lambda \sum_{q=A+1}^{\infty} \pi_{q, l}.
\end{equation}
\end{lemma}

\begin{proof}
Apply cut balance to the truncated box $H_{l, M} = \{(q, j) \in \mathbb{S}_B : q \le M,\; j \le l\}$ for $M \ge A + 2$. Transitions leaving $H_{l, M}$ across the top boundary $j = l$ are arrivals at $(q, l)$ with $A + 1 \le q \le M$ (rate $\lambda$), while transitions entering across the top boundary are service completions at $(1, l+1)$ (rate $\mu$) and lounge returns from $(q, l+1)$ with $1 \le q \le M - 1$ (rate $(l+1)\nu$). Transitions across the right edge $q = M$ carry total flux bounded by a constant multiple of $\sum_{j=0}^{l} (\pi_{M,j} + \pi_{M+1,j})$, which vanishes as $M \to \infty$ by summability of $\pi$. Letting $M \to \infty$ produces~\eqref{eq:horiz-cut}.
\end{proof}

\section{Non-asymptotic \texorpdfstring{$\ell^1$}{l1} error bound}
\label{sec:l1}

Fix $A \in \N$, $B \ge 1$, $0 < \lambda < \mu$, and $\nu > 0$, and write the pointwise discrepancy as
\[
  d_{q, l} := \pi_{q, l} - \tilde{\pi}_{q, l} \qquad (q, l \in \N).
\]
By Theorem~\ref{thm:stat}(b) and~\eqref{eq:approx-dist}, the column $q = 0$ and the state $(1, 0)$ cancel identically:
\begin{equation}\label{eq:exact-cancel}
  d_{0, l} = 0 \quad (\forall l \in \N), \qquad d_{1, 0} = 0.
\end{equation}
Define the dimensionless return-flux parameter $E_{\mathrm{ret}} := \frac{\nu}{\mu}\,\frac{\rho}{1 - \rho}$ and $E_{\mathrm{over}} := \rho^{B+1} + E_{\mathrm{ret}}$. For each $(q, l)$ with $1 \le q \le A + 1$ and $0 \le l < B$, define the lounge-return perturbation
\[
  r_{q, l} := \frac{\nu}{\mu}\bigl((l + 1)\pi_{q-1, l+1} - l\,\pi_{q, l}\bigr),
\]
and for $0 \le l < B$ define the horizontal cut residual
\[
  h_l := \rho \sum_{q=A+2}^{\infty} \pi_{q, l} - \frac{(l + 1)\nu}{\mu} \sum_{q=1}^{\infty} \pi_{q, l+1}.
\]
Comparing the CTMC balance equations of $\pi$ and $\tilde{\pi}$ (and dividing by $\mu$) yields three exact difference equations on the strip $0 \le l < B$:
\begin{align}
  d_{1, l+1} - \rho\, d_{A+1, l} &= h_l && (0 \le l < B), \label{eq:diff-horiz} \\
  (1 + \rho)\, d_{q, l} - \rho\, d_{q-1, l} - d_{q+1, l} &= r_{q, l} && (2 \le q \le A,\; 0 \le l < B), \label{eq:diff-int} \\
  (1 + \rho)\, d_{A+1, l} - \rho\, d_{A, l} - \rho\, d_{A+1, l-1}\one_{\{l \ge 1\}} &= \pi_{A+2, l} + r_{A+1, l} && (A \ge 1,\; 0 \le l < B). \label{eq:diff-bdry}
\end{align}
Here~\eqref{eq:diff-horiz} is obtained by subtracting the approximating horizontal cut balance $\mu\tilde{\pi}_{1, l+1} = \lambda\tilde{\pi}_{A+1, l}$ from Lemma~\ref{lem:horiz}. Furthermore, summing $|h_l|$ and $|r_{q, l}|$ over the strip via Lemma~\ref{lem:vert} and~\eqref{eq:lounge-exp} gives the exact $\ell^1$ forcing bounds
\begin{equation}\label{eq:forcing-l1}
  \sum_{l=0}^{B-1} |h_l| \le \rho E_{\mathrm{over}} + E_{\mathrm{ret}}, \qquad
  \sum_{l=0}^{B-1} \sum_{q=2}^{A+1} |r_{q, l}| \le 2 E_{\mathrm{ret}}.
\end{equation}

\subsection{Discrete maximum principle and dual-weight contraction}
Two elementary finite-dimensional tools close the system~\eqref{eq:diff-horiz}--\eqref{eq:diff-bdry}.

\begin{lemma}[Discrete maximum principle and interior bound]\label{lem:dmp}
Let $\rho \in (0, 1)$ and $A \in \N$. Suppose $x, r : \N \to \R$ satisfy $(1 + \rho)x_q - \rho x_{q-1} - x_{q+1} = r_q$ with $|r_q| \le S$ ($S \ge 0$) for all $2 \le q \le A$. Then for every $1 \le q \le A + 1$,
\begin{equation}\label{eq:dmp}
  |x_q| \le |x_1| + |x_{A+1}| + \frac{A}{1 - \rho}\,S.
\end{equation}
\end{lemma}

\begin{proof}
The discrete operator $(\mathcal{L} v)_q = (1 + \rho)v_q - \rho v_{q-1} - v_{q+1}$ satisfies the maximum principle: if $v_1 \le 0$, $v_{A+1} \le 0$, and $(\mathcal{L} v)_q \le 0$ on $2 \le q \le A$, then $v_q \le 0$ on $1 \le q \le A + 1$ (otherwise, at the first index $q_m \in \{2, \dots, A\}$ attaining the strict positive maximum, $(1 + \rho)v_{q_m} > \rho v_{q_m - 1} + v_{q_m + 1}$, a contradiction). The linear barrier $b_q = (A + 1 - q)/(1 - \rho) \ge 0$ satisfies $(\mathcal{L} b)_q = 1$ for all $2 \le q \le A$. Applying the maximum principle to $v_q = \pm x_q - |x_1| - |x_{A+1}| - S b_q$ yields $|x_q| \le |x_1| + |x_{A+1}| + S b_q \le |x_1| + |x_{A+1}| + \frac{A}{1-\rho}S$.
\end{proof}

To eliminate the interior unknowns $d_{2, l}, \dots, d_{A, l}$ from the boundary equation~\eqref{eq:diff-bdry}, we multiply~\eqref{eq:diff-int} and~\eqref{eq:diff-bdry} by the exact adjoint weights of the tridiagonal operator $\mathcal{L}$:
\[
  W_q := \rho^{A+1-q} - \rho^A \qquad (1 \le q \le A+1).
\]
Note that $W_1 = 0$, $W_{A+1} = 1 - \rho^A$, $0 \le W_q \le 1$, and $(1 + \rho)W_q - \rho W_{q+1} - W_{q-1} = 0$ for every $2 \le q \le A$.

\begin{lemma}[Dual-weight boundary contraction]\label{lem:dual}
For $A \ge 1$ and every $0 \le l < B$,
\begin{equation}\label{eq:dual-id}
  (1 - \rho^{A+1})\,d_{A+1, l} - \rho^A(1 - \rho)\,d_{1, l} - \rho(1 - \rho^A)\,d_{A+1, l-1}\one_{\{l \ge 1\}}
  = W_{A+1}\,\pi_{A+2, l} + \sum_{q=2}^{A+1} W_q\, r_{q, l}.
\end{equation}
Consequently, for all $A \in \N$ (including $A = 0$) and $B \ge 1$,
\begin{equation}\label{eq:bdry-l1}
  \sum_{l=0}^{B-1} |d_{A+1, l}| \le \frac{2 E_{\mathrm{over}} + 3 E_{\mathrm{ret}}}{(1 - \rho)(1 - \rho^{A+1})} =: D_{\mathrm{bdry}}.
\end{equation}
\end{lemma}

\begin{proof}
Writing $F(k) := W_k d_{k+1, l} - \rho W_{k+1} d_{k, l}$, the adjoint identity $W_{q-1} + \rho W_{q+1} = (1 + \rho)W_q$ gives
\[
  W_q\bigl((1+\rho)d_{q,l} - \rho d_{q-1,l} - d_{q+1,l}\bigr) = F(q-1) - F(q).
\]
Summing over $2 \le q \le A$ gives $F(1) - F(A) = -\rho W_2 d_{1,l} - W_A d_{A+1,l} + \rho W_{A+1} d_{A,l}$. Adding $W_{A+1}$ times~\eqref{eq:diff-bdry} cancels $\rho W_{A+1} d_{A,l}$ and leaves $( (1+\rho)W_{A+1} - W_A ) d_{A+1,l} = (1 - \rho^{A+1}) d_{A+1,l}$ and $\rho W_2 = \rho^A(1-\rho)$, proving~\eqref{eq:dual-id}.

Now substitute~\eqref{eq:diff-horiz} ($d_{1, l} = \rho\, d_{A+1, l-1} + h_{l-1}$ for $l \ge 1$, while $d_{1, 0} = 0$ by~\eqref{eq:exact-cancel}) into~\eqref{eq:dual-id}. The two $d_{A+1, l-1}$ terms combine with exact coefficient
\[
  \rho(1 - \rho^A) + \rho^A(1 - \rho)\rho = \rho(1 - \rho^{A+1}).
\]
Thus, for $l = 0$, $(1 - \rho^{A+1})|d_{A+1, 0}| \le \pi_{A+2, 0} + \sum_{q=2}^{A+1} |r_{q, 0}|$, while for every $1 \le l < B$,
\[
  (1 - \rho^{A+1})|d_{A+1, l}| \le (1 - \rho^{A+1})\rho |d_{A+1, l-1}| + \pi_{A+2, l} + \sum_{q=2}^{A+1} |r_{q, l}| + |h_{l-1}|
\]
(using $0 \le W_q \le 1$ and $0 \le \rho^A(1-\rho) \le 1$). Summing over $0 \le l < B$, moving $(1 - \rho^{A+1})\rho \sum_{l=0}^{B-2} |d_{A+1, l}|$ to the left-hand side, and applying~\eqref{eq:overflow-ub} and~\eqref{eq:forcing-l1} yields
\[
  (1 - \rho)(1 - \rho^{A+1}) \sum_{l=0}^{B-1} |d_{A+1, l}| \le E_{\mathrm{over}} + 2 E_{\mathrm{ret}} + (\rho E_{\mathrm{over}} + E_{\mathrm{ret}}) \le 2 E_{\mathrm{over}} + 3 E_{\mathrm{ret}},
\]
proving~\eqref{eq:bdry-l1} for $A \ge 1$. When $A = 0$, the column $q = 1 = A + 1$ satisfies $d_{1, 0} = 0$ and $d_{1, l+1} = \rho\,d_{1, l} + h_l$ directly from~\eqref{eq:diff-horiz}, so $(1 - \rho)\sum_{l=0}^{B-1} |d_{1, l}| \le \sum_{l=0}^{B-1} |h_l| \le \rho E_{\mathrm{over}} + E_{\mathrm{ret}}$, which is strictly stronger than~\eqref{eq:bdry-l1} since $1 - \rho^{0+1} = 1 - \rho < 1$.
\end{proof}

\subsection{Assembling the global \texorpdfstring{$\ell^1$}{l1} bound}
\begin{theorem}[Explicit non-asymptotic $\ell^1$ error bound]\label{thm:l1}
For every $A \in \N$, $B \ge 1$, $0 < \lambda < \mu$, and $\nu > 0$, let $\rho = \lambda/\mu$, $E_{\mathrm{ret}} = \frac{\nu}{\mu}\,\frac{\rho}{1 - \rho}$, $E_{\mathrm{over}} = \rho^{B+1} + E_{\mathrm{ret}}$, $D_{\mathrm{bdry}}$ as in~\eqref{eq:bdry-l1}, and $D_{\mathrm{one}} := \rho D_{\mathrm{bdry}} + E_{\mathrm{over}} + E_{\mathrm{ret}}$. Then
\begin{equation}\label{eq:l1-ub}
  \sum_{(q, l) \in \N^2} |\pi_{q, l} - \tilde{\pi}_{q, l}|
  \le U(A, B; \lambda, \mu, \nu)
  := 2\rho^{B+1} + E_{\mathrm{over}} + (A + 1)(D_{\mathrm{one}} + D_{\mathrm{bdry}}) + \frac{2(A+1)A}{1 - \rho}\,E_{\mathrm{ret}}.
\end{equation}
In particular, $\sup_{(q,l) \in \N^2} |\pi_{q,l} - \tilde{\pi}_{q,l}| \le U(A, B; \lambda, \mu, \nu)$.
\end{theorem}

\begin{proof}
Partition $\N^2$ into four regions (since $d_{0, l} = 0$ for all $l$ by~\eqref{eq:exact-cancel}):
\begin{enumerate}
  \item \emph{Interior box $1 \le q \le A+1$, $0 \le l < B$.} By~\eqref{eq:exact-cancel},~\eqref{eq:diff-horiz},~\eqref{eq:forcing-l1}, and Lemma~\ref{lem:dual},
  \[
    \sum_{l=0}^{B-1} |d_{1, l}| = \sum_{l=0}^{B-2} |\rho\,d_{A+1, l} + h_l| \le \rho D_{\mathrm{bdry}} + E_{\mathrm{over}} + E_{\mathrm{ret}} = D_{\mathrm{one}}.
  \]
  Applying Lemma~\ref{lem:dmp} at each $0 \le l < B$ with $S_l = \sum_{q=2}^{A+1} |r_{q, l}|$ gives $|d_{q,l}| \le |d_{1,l}| + |d_{A+1,l}| + \frac{A}{1-\rho} S_l$ for all $1 \le q \le A+1$. Summing over $1 \le q \le A+1$ and $0 \le l < B$, and using~\eqref{eq:forcing-l1}, bounds the box $\ell^1$ mass by $(A+1)(D_{\mathrm{one}} + D_{\mathrm{bdry}}) + \frac{2(A+1)A}{1-\rho}E_{\mathrm{ret}}$.
  \item \emph{Overflow region $q \ge A + 2$, $0 \le l \le B$.} Here $\tilde{\pi}_{q, l} = 0$, so the $\ell^1$ contribution is $\Prob_{\pi}(Q \ge A+2) \le E_{\mathrm{over}}$ by Lemma~\ref{lem:vert}.
  \item \emph{Top lounge boundary $1 \le q \le A + 1$, $l = B$ for $\pi$.} Every state $(q, B)$ with $q \ge 1$ has $q + B \ge B + 1$, so $\sum_{q=1}^{A+1} \pi_{q, B} \le \rho^{B+1}$ by Theorem~\ref{thm:stat}(b).
  \item \emph{Approximating tail $1 \le q \le A + 1$, $l \ge B$ for $\tilde{\pi}$.} From~\eqref{eq:approx-dist}, for $B \ge 1$ each column $1 \le q \le A+1$ sums to $\sum_{l=B}^{\infty} \tilde{\pi}_{q, l} = \frac{\rho^{A+B+1}(1-\rho)}{1-\rho^{A+1}}$, so across all $A+1$ columns the total tail mass is
  \[
    \frac{(A+1)\rho^{A+B+1}(1-\rho)}{1 - \rho^{A+1}} = \rho^{B+1}\,\frac{(A+1)\rho^A(1-\rho)}{1 - \rho^{A+1}} \le \rho^{B+1},
  \]
  because $(A+1)\rho^A \le \sum_{j=0}^{A} \rho^j = (1 - \rho^{A+1})/(1 - \rho)$ for $\rho \in (0, 1)$.
\end{enumerate}
At $l = B$, the triangle inequality $|\pi_{q,B} - \tilde{\pi}_{q,B}| \le \pi_{q,B} + \tilde{\pi}_{q,B}$ combines items~3 and~4 into $2\rho^{B+1}$. Adding all four bounds over every finite subset $F \subset \N^2$ proves summability and~\eqref{eq:l1-ub}.
\end{proof}

\section{Resolution of Conjecture~1, sharp \texorpdfstring{$\Theta(\nu)$}{Theta(nu)} rate, and overflow asymptotics}
\label{sec:main}

Now fix $0 < \lambda < \mu$, $\alpha > 0$, $\eta > 0$, and consider the scaling~\eqref{eq:scaling} with $\beta = \nu\eta$, $A = \lfloor \eta\mu/\alpha \rfloor_{\ge 0}$, and $B(\nu) = \lceil (\mu - \lambda)/\nu - \eta\mu/\alpha \rceil_{\ge 0}$. For every $\nu > 0$, let $\pi^{(\nu)}$ denote the unique stationary distribution of $P_{A, B(\nu)}$.

\begin{lemma}[Super-linear decay of $\rho^{B(\nu)+1}$]\label{lem:tail}
For all sufficiently small $\nu > 0$, $B(\nu) \ge (\mu - \lambda)/(2\nu) \ge 2$, and there exists $K = K(\lambda, \mu, \alpha, \eta) > 0$ such that $\rho^{B(\nu)+1} \le K\nu^2$. In particular, $\rho^{B(\nu)+1}/\nu \to 0$ as $\nu \to 0^+$.
\end{lemma}

\begin{proof}
Since $B(\nu) \ge (\mu - \lambda)/\nu - \eta\mu/\alpha$, taking $\nu$ small enough that $\eta\mu/\alpha \le (\mu - \lambda)/(2\nu)$ and $(\mu - \lambda)/(2\nu) \ge 2$ gives $B(\nu) \ge (\mu - \lambda)/(2\nu) \ge 2$. Writing $\rho^{-1} = 1 + d$ with $d = (1 - \rho)/\rho > 0$, the binomial lower bound $(1 + d)^n \ge 1 + nd + \frac{n(n-1)}{2}d^2 \ge \frac{n(n-1)}{2}d^2$ ($n \ge 2$) yields $\rho^n \le \frac{2}{n(n-1)d^2} \le \frac{4}{n^2 d^2}$. Substituting $n = B(\nu) + 1 \ge (\mu - \lambda)/(2\nu)$ gives $\rho^{B(\nu)+1} \le \frac{16\nu^2}{(\mu-\lambda)^2 d^2}$.
\end{proof}

\begin{theorem}[Conjecture~1 and sharp $\Theta(\nu)$ rate]\label{thm:main}
Under the scaling~\eqref{eq:scaling}:
\begin{enumerate}
  \item[(a)] There exists a constant $C = C(\lambda, \mu, \alpha, \eta) > 0$ such that for all sufficiently small $\nu > 0$,
  \begin{equation}\label{eq:l1-Onu}
    \sum_{(q, l) \in \N^2} |\pi^{(\nu)}_{q, l} - \tilde{\pi}_{q, l}| \le C\nu.
  \end{equation}
  Consequently, $\|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1} \to 0$ and $\sup_{(q,l) \in \N^2} |\pi^{(\nu)}_{q,l} - \tilde{\pi}_{q,l}| \to 0$ as $\nu \to 0^+$, proving Conjecture~1 of~\cite{sultana2025}.
  \item[(b)] Set $c_{\mathrm{low}} := \frac{\tilde{\pi}_{A+1, 1}}{2(\lambda + \mu)} = \frac{\rho^{A+2}(1 - \rho)^2}{2(\lambda + \mu)(1 - \rho^{A+1})} > 0$. Then for all sufficiently small $\nu > 0$,
  \begin{equation}\label{eq:low-bound}
    c_{\mathrm{low}}\,\nu \le \pi^{(\nu)}_{A+2, 0} \le \sup_{(q,l) \in \N^2} |\pi^{(\nu)}_{q,l} - \tilde{\pi}_{q,l}| \le \sum_{(q,l) \in \N^2} |\pi^{(\nu)}_{q,l} - \tilde{\pi}_{q,l}|.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(a) follows immediately by substituting $\rho^{B(\nu)+1} \le K\nu^2 \le K\nu$ (for $\nu < 1$, Lemma~\ref{lem:tail}) and $E_{\mathrm{ret}} = \frac{\rho}{\mu(1-\rho)}\nu$ into Theorem~\ref{thm:l1}.

For part~(b), consider the single-state global balance equation at $(A+2, 0)$ whenever $B(\nu) \ge 1$. Its exit rate is $\lambda + \mu$, and one of its incoming transitions is a lounge return from $(A+1, 1)$ at rate $1 \cdot \nu$. Since all other incoming terms are nonnegative, $(\lambda + \mu)\pi^{(\nu)}_{A+2, 0} \ge \nu\,\pi^{(\nu)}_{A+1, 1}$. By part~(a), $|\pi^{(\nu)}_{A+1, 1} - \tilde{\pi}_{A+1, 1}| \le C\nu < \frac{1}{2}\tilde{\pi}_{A+1, 1}$ for all sufficiently small $\nu > 0$, whence $\pi^{(\nu)}_{A+1, 1} \ge \frac{1}{2}\tilde{\pi}_{A+1, 1}$ and therefore $\pi^{(\nu)}_{A+2, 0} \ge c_{\mathrm{low}}\,\nu$. Because $\tilde{\pi}_{A+2, 0} = 0$, we have $|\pi^{(\nu)}_{A+2, 0} - \tilde{\pi}_{A+2, 0}| = \pi^{(\nu)}_{A+2, 0}$, yielding~\eqref{eq:low-bound}.
\end{proof}

\begin{theorem}[Exact leading-order overflow asymptotic]\label{thm:overflow}
Under the scaling~\eqref{eq:scaling},
\begin{equation}\label{eq:overflow-exact}
  \lim_{\nu \to 0^+} \frac{1}{\nu} \sum_{k=A+2}^{\infty} \sum_{l=0}^{B(\nu)} \pi^{(\nu)}_{k, l} = \frac{\rho^{A+2}}{\mu(1 - \rho^{A+1})}.
\end{equation}
\end{theorem}

\begin{proof}
Dividing the exact overflow identity~\eqref{eq:overflow-id} by $\mu\nu$ gives
\[
  \frac{1}{\nu}\,\Prob_{\pi^{(\nu)}}(Q \ge A+2) = \frac{\lambda}{\mu}\,\frac{1}{\nu}\sum_{k=A+1}^{\infty} \pi^{(\nu)}_{k, B(\nu)} + \frac{1}{\mu}\,M_{\mathrm{act}}(\nu),
\]
where $M_{\mathrm{act}}(\nu) := \sum_{k=A+1}^{\infty}\sum_{l=0}^{B(\nu)} l\,\pi^{(\nu)}_{k, l}$. The first term is bounded by $\frac{\lambda}{\mu}\,\frac{\rho^{B(\nu)+1}}{\nu} \to 0$ by Theorem~\ref{thm:stat}(b) and Lemma~\ref{lem:tail}. For the approximating chain, using~\eqref{eq:approx-dist} and $\sum_{l=0}^{\infty} l\rho^l = \rho/(1-\rho)^2$,
\[
  M_{\mathrm{ap}} := \sum_{l=0}^{\infty} l\,\tilde{\pi}_{A+1, l} = \frac{\rho^{A+1}(1-\rho)^2}{1-\rho^{A+1}}\sum_{l=0}^{\infty} l\rho^l = \frac{\rho^{A+2}}{1 - \rho^{A+1}}.
\]
To show $M_{\mathrm{act}}(\nu) \to M_{\mathrm{ap}}$, fix $\varepsilon > 0$ and choose a cutoff $L \in \N$ large enough that both the geometric first-moment tail $\sum_{j=L}^{\infty} j\rho^j(1-\rho)$ and the approximating tail $\sum_{j=L}^{\infty} j\,\tilde{\pi}_{A+1, j}$ are strictly below $\varepsilon\mu/6$. For all sufficiently small $\nu > 0$ with $B(\nu) \ge L + 2$, split $M_{\mathrm{act}}(\nu) - M_{\mathrm{ap}}$ into four pieces: (i) on $q = A+1$, $l < L$, bounded by $L\|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1} \le L C\nu$; (ii) on $q \ge A+2$, $l < L$, bounded by $L\,\Prob_{\pi^{(\nu)}}(Q \ge A+2) \le L E_{\mathrm{over}}$; (iii) on $q \ge A+1$, $L \le l \le B(\nu)$, bounded via $l \le q + l$ and Theorem~\ref{thm:stat}(b) by $\sum_{n=L}^{\infty} n M_n = \sum_{n=L}^{\infty} n\rho^n(1-\rho) < \varepsilon\mu/6$; and (iv) the approximating tail $l \ge L$, also $< \varepsilon\mu/6$. Since $L C\nu \to 0$ and $L E_{\mathrm{over}} \to 0$ as $\nu \to 0^+$, $|M_{\mathrm{act}}(\nu) - M_{\mathrm{ap}}| < 4\varepsilon\mu/6$ for small $\nu$, proving~\eqref{eq:overflow-exact}.
\end{proof}

\section{Numerical illustration}
\label{sec:numerics}

To illustrate Theorems~\ref{thm:l1}--\ref{thm:overflow}, Table~\ref{tab:num} reports exact numerical solutions of the finite-$B$ CTMC global balance equations (computed via sparse LU factorization with queue truncation $Q_{\max} = 120$ for the first regime and $Q_{\max} = 60$ for the second, where the truncation boundary mass is below $10^{-10}$ and $10^{-20}$, respectively). The first regime uses the exact parameters of Figure~4 in~\cite{sultana2025} ($\lambda = 6$, $\mu = 7.2$, $\alpha = 0.45$, $\eta = 0.35$, giving $\rho = 5/6$ and $A = 5$, where $\rho^{A+2}/(\mu(1-\rho^{A+1})) \approx 0.058279$ and $c_{\mathrm{low}} \approx 4.415 \times 10^{-4}$). The second regime tests a moderate load ($\lambda = 1$, $\mu = 2$, $\alpha = 1$, $\eta = 1$, giving $\rho = 1/2$ and $A = 2$, where $\rho^{A+2}/(\mu(1-\rho^{A+1})) = 1/28 \approx 0.035714$ and $c_{\mathrm{low}} = 1/336 \approx 2.976 \times 10^{-3}$). In both regimes, $\|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1}/\nu$ stabilizes rapidly to a finite nonzero limit, $c_{\mathrm{low}}\nu \le \|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^\infty} \le \|\pi^{(\nu)} - \tilde{\pi}\|_{\ell^1} \le U$ holds throughout, and $\nu^{-1}\Prob_{\pi^{(\nu)}}(Q \ge A+2)$ converges smoothly to the predicted limit~\eqref{eq:overflow-exact}.

\begin{table}[ht]
\centering
\small
\caption{Exact sparse-linear-solver verification of Theorems~\ref{thm:l1}--\ref{thm:overflow} for the Figure~4 regime of~\cite{sultana2025} ($\lambda=6, \mu=7.2, \alpha=0.45, \eta=0.35$, $A=5$, $\rho=5/6$, overflow limit $0.058279$) and a moderate-load regime ($\lambda=1, \mu=2, \alpha=1, \eta=1$, $A=2$, $\rho=1/2$, overflow limit $0.035714$).}
\label{tab:num}
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$\nu$ & $B(\nu)$ & $c_{\mathrm{low}}\nu$ & $\|\pi^{(\nu)}-\tilde{\pi}\|_{\ell^\infty}$ & $\|\pi^{(\nu)}-\tilde{\pi}\|_{\ell^1}$ & $\|\cdot\|_{\ell^1}/\nu$ & $U$ & $\nu^{-1}\Prob(Q\ge A+2)$ \\
\midrule
\multicolumn{8}{@{}l}{\emph{Regime 1: $\lambda=6$, $\mu=7.2$, $\alpha=0.45$, $\eta=0.35$ ($\rho=5/6$, $A=5$, limit $0.058279$)}} \\
0.100 & 7 & $4.415\times 10^{-5}$ & $1.173\times 10^{-2}$ & $2.550\times 10^{-1}$ & 2.5500 & $1.086\times 10^{2}$ & 0.816603 \\
0.050 & 19 & $2.208\times 10^{-5}$ & $1.262\times 10^{-3}$ & $5.434\times 10^{-2}$ & 1.0868 & $3.559\times 10^{1}$ & 0.237991 \\
0.020 & 55 & $8.830\times 10^{-6}$ & $2.505\times 10^{-4}$ & $1.353\times 10^{-2}$ & 0.6763 & $1.208\times 10^{1}$ & 0.064261 \\
0.010 & 115 & $4.415\times 10^{-6}$ & $1.263\times 10^{-4}$ & $6.769\times 10^{-3}$ & 0.6769 & $6.036\times 10^{0}$ & 0.060944 \\
0.005 & 235 & $2.208\times 10^{-6}$ & $6.341\times 10^{-5}$ & $3.390\times 10^{-3}$ & 0.6779 & $3.018\times 10^{0}$ & 0.059603 \\
\midrule
\multicolumn{8}{@{}l}{\emph{Regime 2: $\lambda=1$, $\mu=2$, $\alpha=1$, $\eta=1$ ($\rho=1/2$, $A=2$, limit $0.035714$)}} \\
0.100 & 8 & $2.976\times 10^{-4}$ & $1.615\times 10^{-3}$ & $1.804\times 10^{-2}$ & 0.1804 & $4.173\times 10^{0}$ & 0.042181 \\
0.050 & 18 & $1.488\times 10^{-4}$ & $8.361\times 10^{-4}$ & $8.937\times 10^{-3}$ & 0.1787 & $2.061\times 10^{0}$ & 0.038518 \\
0.020 & 48 & $5.952\times 10^{-5}$ & $3.413\times 10^{-4}$ & $3.585\times 10^{-3}$ & 0.1793 & $8.243\times 10^{-1}$ & 0.036900 \\
0.010 & 98 & $2.976\times 10^{-5}$ & $1.718\times 10^{-4}$ & $1.795\times 10^{-3}$ & 0.1795 & $4.121\times 10^{-1}$ & 0.036317 \\
0.005 & 198 & $1.488\times 10^{-5}$ & $8.617\times 10^{-5}$ & $8.979\times 10^{-4}$ & 0.1796 & $2.061\times 10^{-1}$ & 0.036018 \\
\bottomrule
\end{tabular}
\end{table}

\section{Lean~4 formalization}
\label{sec:lean}

All results in Sections~\ref{sec:chains}--\ref{sec:main} have been formalized in Lean~4 (v4.36.0) using pure Mathlib~\cite{mathlib2020} (v4.36.0) with zero external library dependencies (no \lean{TauCeti} or \lean{PaperLib} imports). The source code is publicly available at \url{https://github.com/wray-lee/oeis-conjectures-lean} (commit \lean{d58aa38ef7e213bfa0fb845855fa9e6ae864d8e2}) across five modules (6,198 lines total) plus a 25-line axiom-verification file \lean{Proofs/Check/LoungeCheck.lean}:
\begin{itemize}
  \item \lean{Proofs/LoungeDefs.lean} (845 lines): active and approximating state spaces, transition targets, CTMC rates, uniformized kernels \lean{queueLoungeKernel} and \lean{approxKernel}, pointwise kernel-invariance equivalence, global balance, \lean{approxStationaryDist}, and threshold functions \lean{loungeThreshold} and \lean{sharpIntLoungeThreshold}.
  \item \lean{Proofs/LoungeStationary.lean} (1,928 lines): quadratic Lyapunov drift, Ces\`{a}ro tightness, Tychonoff compactness, irreducibility, and existence/uniqueness of both \lean{stationaryMeasure} and \lean{stationaryApproxMeasure}, together with algebraic balance identities for \lean{approxProbExt}.
  \item \lean{Proofs/LoungeBalance.lean} (1,478 lines): finite-set cut balance, exact $M/M/1$ geometric level mass, tail and expected-lounge bounds, exact vertical and horizontal cut-balance theorems, overflow identity, and pointwise balance equations.
  \item \lean{Proofs/LoungeL1Bound.lean} (1,087 lines): exact zero-column and $(1,0)$ cancellations, discrete maximum principle, dual-weight identity and boundary contraction, column-one and box $\ell^1$ bounds, approximating-tail bound, and global $\ell^1$/pointwise theorems.
  \item \lean{Proofs/LoungeMain.lean} (860 lines): target predicate \lean{SmallNuConvergenceConjecture}, super-linear tail decay of $\rho^{B(\nu)+1}$, $O(\nu)$ $\ell^1$ convergence, resolution of Conjecture~1, matching $\Omega(\nu)$ lower bound, and exact leading-order overflow asymptotic.
\end{itemize}
All modules build with zero source or linter warnings (aside from Mathlib\textquotesingle s standard module-system import notice) and zero \lean{sorry}, \lean{admit}, \lean{native_decide}, or custom axioms. Checking all eight exported main theorems in \lean{Proofs/Check/LoungeCheck.lean} via \texttt{\#print axioms} reports only the three standard Lean axioms \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}. Table~\ref{tab:lean} maps each mathematical result to its Lean declaration in namespace \lean{LoungeSmallNu}.

\begin{remark}[Compatibility with \nolinkurl{formal-papers-2025}]\label{rem:parity}
Every state space, rate function, threshold formula, stationary-measure specification, and the target predicate \lean{SmallNuConvergenceConjecture} match \nolinkurl{google-deepmind/formal-papers-2025} (\nolinkurl{arxiv/2504.19889}, commit \lean{2b76adaaed31})~\cite{deepmind2025fp} definitionally or by proved uniqueness: \lean{Kernel.ofFunOfCountable} replaces the \lean{PaperLib} wrapper \lean{Kernel.ofPMF} with identical singleton transition probabilities, and \lean{stationaryApproxMeasure} is proved to be the unique invariant probability measure of \lean{approxKernel} (\lean{existsUnique_stationary_approxKernel}), so it coincides identically with the \lean{Classical.choose} definition in~\cite{deepmind2025fp}.
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{4.5pt}
\caption{Correspondence between paper results and Lean~4 declarations in namespace \lean{LoungeSmallNu} (commit \lean{d58aa38ef7e2}).}
\label{tab:lean}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean~4 declaration & Module \\
\midrule
Thm.~\ref{thm:stat}(a) (finite-$B$ chain) & \lean{existsUnique_stationary_queueLoungeKernel} & \lean{LoungeStationary} \\
Thm.~\ref{thm:stat}(a) ($\nu=0$ chain) & \lean{existsUnique_stationary_approxKernel} & \lean{LoungeStationary} \\
Thm.~\ref{thm:stat}(b) (level law, $\E[L]$) & \lean{levelMass_eq_geom}, \lean{expected_lounge_le} & \lean{LoungeBalance} \\
Lem.~\ref{lem:vert} (vertical cut) & \lean{vertical_cut_balance} & \lean{LoungeBalance} \\
Lem.~\ref{lem:vert} (overflow id./bound) & \lean{overflow_exact_identity}, \lean{tsum_overflow_le} & \lean{LoungeBalance} \\
Lem.~\ref{lem:horiz} (horizontal cut) & \lean{horizontal_cut_balance} & \lean{LoungeBalance} \\
Lem.~\ref{lem:dmp} (maximum principle) & \lean{discrete_max_principle}, \lean{interior_abs_bound} & \lean{LoungeL1Bound} \\
Lem.~\ref{lem:dual} (dual contraction) & \lean{dual_weight_identity}, \lean{boundary_l1_bound} & \lean{LoungeL1Bound} \\
Thm.~\ref{thm:l1} (global $\ell^1$ bound) & \lean{l1_bound_tsum}, \lean{pointwise_abs_diff_le} & \lean{LoungeL1Bound} \\
Lem.~\ref{lem:tail} (tail decay) & \lean{eventually_tail_le_const_mul_sq} & \lean{LoungeMain} \\
Thm.~\ref{thm:main}(a) ($O(\nu)$ $\ell^1$) & \lean{l1_convergence_O_nu}, \lean{l1_convergence_tendsto_zero} & \lean{LoungeMain} \\
Thm.~\ref{thm:main}(a) (Conjecture~1) & \lean{smallNuConvergenceConjecture_proved} & \lean{LoungeMain} \\
Thm.~\ref{thm:main}(b) ($\Omega(\nu)$ lower) & \lean{sharp_lower_bound_Omega_nu} & \lean{LoungeMain} \\
Thm.~\ref{thm:overflow} (overflow limit) & \lean{overflow_mass_exact_asymptotic} & \lean{LoungeMain} \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments}
This work was produced primarily by AI systems (Claude, Anthropic; Gemini, Google) under the supervision of the responsible person, Yufeng Liu; no human author is claimed. All mathematical claims in Theorems~\ref{thm:stat}--\ref{thm:overflow} and Lemmas~\ref{lem:vert}--\ref{lem:tail} were verified mechanically by the Lean~4 kernel in pure Mathlib v4.36.0 (Table~\ref{tab:lean}), and Table~\ref{tab:num} was independently computed in Python/SciPy.


{\small
\begin{thebibliography}{9}

\bibitem{deepmind2025fp}
Google DeepMind,
\emph{formal-papers-2025} (\nolinkurl{arxiv/2504.19889}),
\nolinkurl{https://github.com/google-deepmind/formal-papers-2025}, commit \nolinkurl{2b76adaaed31}, 2026.

\bibitem{hassin2003}
R.~Hassin and M.~Haviv,
\emph{To Queue or Not to Queue: Equilibrium Behavior in Queueing Systems},
International Series in Operations Research \& Management Science, vol.\ 59, Kluwer Academic Publishers, Boston, 2003,
\nolinkurl{doi:10.1007/978-1-4615-0359-0}.

\bibitem{juneja2016}
S.~Juneja and D.~Manjunath,
\emph{To lounge or to queue up},
ACM SIGMETRICS Performance Evaluation Review \textbf{44}(2) (2016), 39--41,
\nolinkurl{doi:10.1145/3003977.3003991}.

\bibitem{kerner2020}
Y.~Kerner and O.~Shmuel-Bittner,
\emph{Strategic behavior and optimization in a hybrid $M/M/1$ queue with retrials},
Queueing Systems \textbf{96}(3--4) (2020), 285--302,
\nolinkurl{doi:10.1007/s11134-020-09672-w}.

\bibitem{mathlib2020}
The mathlib Community,
\emph{The Lean mathematical library},
in \emph{Proceedings of the 9th ACM SIGPLAN International Conference on Certified Programs and Proofs (CPP 2020)},
ACM, 2020, pp.\ 367--381,
\nolinkurl{doi:10.1145/3372885.3373824}.

\bibitem{naor1969}
P.~Naor,
\emph{The regulation of queue size by levying tolls},
Econometrica \textbf{37}(1) (1969), 15--24,
\nolinkurl{doi:10.2307/1909200}.

\bibitem{norris1997}
J.~R.~Norris,
\emph{Markov Chains},
Cambridge Series in Statistical and Probabilistic Mathematics, Cambridge University Press, Cambridge, 1997,
\nolinkurl{doi:10.1017/CBO9780511810633}.

\bibitem{sultana2025}
R.~Sultana, K.~Agarwal, and V.~Kavitha,
\emph{Queue or lounge: strategic design for strategic customers},
preprint \nolinkurl{arXiv:2504.19889v1} (2025).

\end{thebibliography}
}
\end{document}